\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\fi
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[hidelinks,pdfauthor={Rusty}]{hyperref}
\begin{document}
\begin{center}
{\Large Dense orbits of coprime multipliers on tori\par}
\smallskip
Rusty \, $\cdot$ \, \small Research note for independent review $\cdot$ AI-assisted draft \, $\cdot$ \, \href{https://github.com/vibdev/torus-density}{\underline{Lean proofs}}
\end{center}
\begin{abstract}
Let $d+1$ pairwise coprime integers greater than one act by scalar multiplication on the $d$-torus. We prove that every totally irrational point has dense orbit. More generally, every proper closed forward-invariant set lies in a finite union of kernels of nonzero integer linear forms. The proof uses Sperner’s lemma to pass from approximate relations at many scales to a single relation at the original scale.
\end{abstract}
\section*{1. One more multiplier}

On the circle, multiplication by 2 and 3 gives a dense joint orbit for every irrational starting point [F]. On the two-torus the same two multipliers can miss an open set even when the coordinates and 1 are rationally independent [T]. Adding multiplication by 5 restores density, by Yu’s theorem [Y, Theorem 1.7]. Lindenstrauss and Wang had announced a homogeneity result for topological self-joinings on the circle for any three pairwise coprime multipliers [LW, p. 1308], as Yu notes in [Y, Remark 1.8].

Write $\mathbb T=\mathbb R/\mathbb Z$. Fix $d\ge1$ and pairwise coprime integers $b_1,\ldots,b_{d+1}>1$. Put
\begin{equation*}
G=\{b_1^{e_1}\cdots b_{d+1}^{e_{d+1}}: e_i\in\mathbb Z_{\ge0}\}.
\end{equation*}
Each $h\in G$ multiplies all coordinates by the same integer. For an integer row $w$ write $wx=\sum_i w_i x_i$ in $\mathbb T$.

Maucourant [M] reformulated a question of Meiri and Peres [MP, Question 5.2]. Must every proper closed invariant set lie in a finite union of proper rational affine subtori?

\textbf{Theorem.} If $F\subsetneq\mathbb T^d$ is closed and $b_i F\subseteq F$ for every $i$, there is a finite set $V$ of nonzero integer rows such that
\begin{equation*}
F\subseteq\bigcup_{w\in V}\{x\in\mathbb T^d:wx=0\}.
\end{equation*}

\textbf{Corollary.} If $1,x_1,\ldots,x_d$ are linearly independent over $\mathbb Q$, then $Gx$ is dense in $\mathbb T^d$.

Indeed, the orbit closure is closed and invariant, and no row as in the theorem vanishes at such a point. We call these points \emph{totally irrational}.

\textbf{Sharpness.} Maucourant [M, Theorem 2] constructed nondense orbits of totally irrational points in dimension $2k$ for nonlacunary semigroups with $k$ distinct generators. The companion construction [N] brings the dimension down to $k$. Thus for $d\ge2$ any $d$ multipliers admit a totally irrational point with nondense orbit. On the circle one can take an irrational number whose expansion in the given base never contains two consecutive zeros.

For $d\ge2$, even arbitrarily many generators need not suffice if they all share a prime factor. Abramoff, Berend and Kolesnik [ABK, Theorem 3.15] give examples in which the accumulation set is the union of the coordinate circles.

\textbf{Outline.} Following Yu [Y, §5], we trace points near a rational subtorus back through their preimages. Different relations may hold at different preimages. Lemma 1 handles a finite list of relations, first to obtain a full projection and then to derive a contradiction at a nonzero torsion level.

\clearpage
\section*{2. A finite test for approximate relations}

Write $\|t\|$ for the distance of $t\in\mathbb T$ to zero. In this section take $s+1$ pairwise coprime bases $b_i>1$ in dimension $s\ge1$, with semigroup $G$ as above and $B=\prod_i b_i$.

\textbf{Lemma 1.} Let $V$ be a finite nonempty set of nonzero integer rows of length $s$. There is an integer $J\ge1$, depending only on $V$ and the bases, with the following property. For $y_j\in\mathbb T^s$ and real $T_j\ge1$, if
\begin{equation*}
\max_{h\in G,\ T_j/B\le h\le T_j}\min_{v\in V}\|hv y_j\|\longrightarrow0,
\end{equation*}
then
\begin{equation*}
T_j\min_{v\in V}\|Jv y_j\|\longrightarrow0.
\end{equation*}
In particular, the row realizing the minimum may vary with $h$, and $T_j$ need not tend to infinity.

\textbf{Proof.} Triangulate the simplex $\{t_i\ge0,\ \sum_i t_i=1\}$ with mesh at most $(\log 2)/(1+\log T_j)$. At each vertex $t$ set
\begin{equation*}
h_t=\prod_i b_i^{\lfloor t_i\log T_j/\log b_i\rfloor}.
\end{equation*}
Then $T_j/B\le h_t\le T_j$. Along an edge each exponent changes by at most one, so both terms of the reduced fraction $h_t/h_u$ divide $B$.

Label $t$ by a row minimizing $\|h_t v y_j\|$. For each nonempty face $\sigma$ of the triangulation let $W_\sigma$ be the rational span of its labels. For every vertex $t$ of $\sigma$ and every $v\in V\cap W_\sigma$ we have, uniformly,
\begin{equation*}
\|J h_t v y_j\|=o(1). \tag{1}
\end{equation*}
Indeed, fix one expression for $v$ in each subset of $V$ spanning it. For a label at $u$ multiply its coefficient by $h_t/h_u$, choosing one vertex per label. The resulting coefficients range over a finite set. Clearing their denominators by $J$ expresses the argument in (1) as a sum of the small errors with bounded integer coefficients.

Color the barycenter of $\sigma$ by $\dim W_\sigma$, one of $s$ colors. Some connected component of a single color in the edge graph of the barycentric subdivision meets every facet of the original simplex. For this form of the generalized Y theorem see \href{https://arxiv.org/pdf/2011.12273\#page=1}{Duliński, Theorem 1.1}. We recall the missing-facet argument of \href{https://arxiv.org/pdf/2008.03675\#page=7}{Dunkelman et al., Theorem 3.3}. If the assertion fails, label each component by an index $i$ of a facet $t_i=0$ it misses. A vertex on $t_i=0$ cannot receive label $i$, so Sperner’s lemma [S] applies. A simplex with all $s+1$ labels must have two vertices of the same color. They share an edge, so they received the same label, a contradiction.

Adjacent barycenters represent nested faces. Thus the spans agree throughout the component. The vertices of the corresponding faces form a connected graph meeting every facet. In particular their scales have gcd one, since for each $i$ some scale is coprime to $b_i$.

Choose a label $v$ in the common span, lift $Jv y_j$ to $\beta\in\mathbb R$, and let $n_t$ be a nearest integer to $h_t\beta$. On an edge with $h_t/h_u=a/b$ in lowest terms, (1) gives $|bn_t-an_u|\le(a+b)o(1)<1$ for large $j$. Thus all $n_t/h_t$ agree. The gcd makes their common value an integer, so $T_j\|Jv y_j\|\le B|h_t\beta-n_t|\to0$.

\clearpage
\section*{3. A full projection}

Call a set \emph{covered} if it admits the finite cover in the theorem. We induct on $d$. For $d=1$ we use the closed-set form of Furstenberg’s circle theorem [F, Part IV], also stated in [Y, Theorem 1.1 and Remark 1.2]. Two coprime integers greater than one have irrational logarithm ratio, since no positive powers of them agree. Thus every proper closed forward-invariant set is a finite set of rational points. Their common denominator kills them all.

Now let $d\ge2$. Suppose a proper closed invariant set $F$ is not covered. Enumerate the nonzero integer rows $w_i$, put $B=\prod b_i$, and choose $z_j\in B^j F$ with $w_i z_j\ne0$ for $i\le j$. Otherwise the rows $B^j w_i$ for $i\le j$ would cover $F$. Put $\delta_j=\min_{i\le j}\|w_i z_j\|$.

Let $U\subset F$ consist of all subsequential limits of $h_j z_j$ with $h_j\in G$ and $h_j\delta_j\to\infty$. This set is nonempty, compact by diagonal selection, and forward invariant. Write $y_j$ for the projection of $z_j$ on its last $d-1$ coordinates.

The projection of $U$ is full. Otherwise fix any $d$ generators, with product $B_0$. By induction a finite list $V$ of rows covers the projection. For the integer $J$ of Lemma 1, $\min_v\|Jv y_j\|>0$ eventually, since each $(0,Jv)$ occurs in the enumeration. Choose $T_j$ so large that this minimum times $T_j$ is at least one and $T_j\delta_j\ge j$. As $h$ ranges over products of the chosen generators in $[T_j/B_0,T_j]$, the points $h z_j$ approach $U$ uniformly, since any subsequence staying a positive distance away would have a further limit in $U$. The finite test at $y_j$ gives a contradiction.

\textbf{A compatible sequence.} Fix one generator $q$. Choose a dense sequence $u_n\in\mathbb T^{d-1}$ with $u_0=0$ and $q u_{n+1}=u_n$. Indeed successive distant preimages form arbitrarily fine grids, so we can visit each member of a countable open basis in turn. Lift to $(x_n,u_n)\in U$ satisfying the same recurrence by compactness, lifting at the last level of each finite segment and multiplying down.

If $x_0$ is irrational, so is each $x_n$. For each of two other generators choose a positive power congruent to one modulo $q^n$. These powers fix $u_n$ and give a dense first coordinate by Furstenberg. This would fill $F$. Thus $D x_0=0$ for some positive integer $D$.

\textbf{Lemma 2.} For each generator $p\ne q$ there is an integer $C>0$, independent of $n$, such that powers of $p$ modulo $q^n$ include every class $1+Ck$.

\textbf{Proof.} By coprimality choose $L\ge1$ so that $C=p^L-1$ is divisible by $q^2$. For $m\ge0$,
\begin{equation*}
 (1+C)^{q^m}\equiv1+Cq^m\pmod{Cq^{m+1}}.
\end{equation*}
Indeed the case $m=0$ is immediate. Raise to the $q$th power and use $Cq^{m+2}\mid(Cq^m)^2$ to discard all terms of degree at least two. Starting with $1$ modulo $C$, we can therefore lift a power already correct modulo $Cq^m$ to one correct modulo $Cq^{m+1}$ by multiplying by a suitable power of $(1+C)^{q^m}$. This proves the assertion after $n$ steps.

\clearpage
\section*{4. A common relation and a proper section}

First observe that $AF$ is proper for every nonsingular integer matrix $A$. Indeed, if $AF$ were the whole torus, then the translates of $F$ by the finite kernel of $A$ would cover the torus. One of these closed sets would have interior. But any open ball in $F$ expands under powers of a generator to cover the torus.

Put $a_n=D(x_n,u_n)$. Since $q^n a_n=0$, Lemma 2 and invariance under $p$ give
\begin{equation*}
 a_n+H_n\subseteq DF,\qquad H_n=\langle C a_n\rangle.
\end{equation*}
The groups $H_n$ are nested since $q a_{n+1}=a_n$. If their union were dense, compactness would make $H_n$ an $\varepsilon$-net for all sufficiently large $n$, for each $\varepsilon>0$. The same would hold for its translate, contradicting the properness of the closed set $DF$.

Some nonzero integer row annihilates the closure of this union. Indeed, otherwise Haar probability on the subgroup would integrate every nonconstant character to zero, and hence equal Haar probability on the torus by Fourier uniqueness. Multiplying the row by $CD$ gives a row $w$ with $w(x_n,u_n)=0$ for all $n$. Its first entry is nonzero by density of the $u_n$.

Let $A$ have first row $w$ and leave the last coordinates unchanged. Thus $A$ is nonsingular. Put $F'=AF$ and $U'=AU$. By closedness and density of the $u_n$, $\{0\}\times\mathbb T^{d-1}\subset U'$.

\textbf{A proper section.} We now allow $q$ to vary. For each generator $q$ put $K_q=\bigcap_{n\ge0} q^n F'$, so $qK_q=K_q$ by compactness. Indeed, for each $z\in K_q$ the nonempty compact sets $q^{-1}\{z\}\cap q^n F'$ are nested. Consider
\begin{equation*}
 Y_q=\{v:\text{there exists }r\ne0\text{ with }qr=0\text{ and }(r,v)\in K_q\}.
\end{equation*}
There are only $q-1$ possible values of $r$, and each other generator permutes them. Thus $Y_q$ is compact and invariant under the remaining $d$ generators. It is proper. Otherwise choose $v$ totally irrational there and take successive $q$-preimages in $K_q$ of $(r,v)$. All last-coordinate vectors remain totally irrational. Over each first coordinate $r_n$ of these points, powers of the remaining generators fixing $r_n$ fill the entire fiber by induction, since those powers are still pairwise coprime.

The order $m_n$ of $r_n$ divides $q^{n+1}$ but not $q^n$, since $q^n r_n=r\ne0$. Thus some prime dividing $q$ occurs in $m_n$ to exponent at least $n+1$. By Lemma 2, with $C$ chosen for this $q$, powers of another generator carry the full fiber onto full fibers over $(1+Ck)r_n$, since multiplication on the remaining coordinates is surjective. These points form a grid of size $m_n/\gcd(m_n,C)\to\infty$, contradicting properness of $F'$. Thus induction covers $Y_q$.

\clearpage
\section*{5. The first nonzero digit}

Choose a totally irrational $y_*\in\mathbb T^{d-1}$. Since $(0,y_*)\in U'$, the definition of $U$ gives a subsequence along which
\begin{equation*}
 (h_j w z_j,h_j y_j)\to(0,y_*),\qquad h_j\delta_j\to\infty.
\end{equation*}
Let $\alpha_j\to0$ represent the first entry and let $m_j$ be the nearest integer to $h_j$ times a real lift of $w z_j$. Eventually $w$ is among the first $j$ rows, so $h_j\nmid m_j$, as divisibility would give $h_j\delta_j\le|\alpha_j|$. By pairwise coprimality, some generator $q$ occurs in $h_j$ to a power that does not divide $m_j$. Pass to a subsequence with this $q$ fixed.

Let $Q_j$ be the \textbf{first} positive power of $q$ that does not divide $m_j$. Then $h_j/Q_j\in G$. At this scale the first coordinate is
\begin{equation*}
 r_j+\alpha_j/Q_j,\qquad r_j=m_j/Q_j\bmod1,\qquad r_j\ne0,\quad qr_j=0.
\end{equation*}
Write $v_j=(h_j/Q_j)y_j$.

For every product $h\le Q_j$ of the other generators, the point $(h r_j+h\alpha_j/Q_j,h v_j)$ lies in $q^j F'$ since $z_j\in B^j F$. Here $h r_j$ remains nonzero by coprimality and the error is at most $|\alpha_j|$. For any such choices of $h$, every cluster point lies in the nested intersection $K_q$ and has nonzero first coordinate killed by $q$. Thus $Y_q$ is nonempty and $h v_j$ approaches it uniformly.

Apply Lemma 1 with $T_j=Q_j$ to a cover of $Y_q$. It gives
\begin{equation*}
 \min_v\|Jv h_j y_j\|\le Q_j\min_v\|Jv v_j\|\to0,
\end{equation*}
Yet the minimum on the left tends to $\min_v\|Jv y_*\|>0$, since the list is finite and $y_*$ is totally irrational. This contradiction proves the theorem.

\textbf{Acknowledgments.} Han Yu suggested asking whether $d+1$ multipliers suffice in dimension $d$. His \href{https://math-hanyu.github.io/fu_1.pdf}{elementary proof of the circle theorem} also guided the formalization of the base case.

\textbf{Formalization and disclosure.} AI systems developed the proof, drafted the text and wrote the Lean formalization. The Lean 4 declarations TorusDensity.finite\_cover and TorusDensity.dense\_orbit prove the theorem and corollary. The formal proof includes the circle case. The manuscript awaits independent mathematical review.

\section*{References}

\par\smallskip\noindent\hangindent=3.8em\makebox[3.8em][l]{[ABK]}M. Abramoff, D. Berend and G. Kolesnik, \href{https://doi.org/10.1007/s11856-024-2696-8}{Density modulo 1 and Hardy fields}, \emph{Israel J. Math.} \textbf{267} (2025), 171–203.
\par\smallskip\noindent\hangindent=3.8em\makebox[3.8em][l]{[F]}H. Furstenberg, \href{https://mathweb.ucsd.edu/~asalehig/F_Disjointness.pdf}{Disjointness in ergodic theory, minimal sets, and a problem in Diophantine approximation}, \emph{Math. Systems Theory} \textbf{1} (1967), 1–49.
\par\smallskip\noindent\hangindent=3.8em\makebox[3.8em][l]{[LW]}E. Lindenstrauss and Z. Wang, \href{https://math.huji.ac.il/~elon/Publications/topojoining.pdf}{Topological self-joinings of Cartan actions by toral automorphisms}, \emph{Duke Math. J.} \textbf{161} (2012), 1305–1350.
\par\smallskip\noindent\hangindent=3.8em\makebox[3.8em][l]{[M]}F. Maucourant, \href{https://doi.org/10.4007/annals.2010.171.557}{A nonhomogeneous orbit closure of a diagonal subgroup}, \emph{Ann. of Math.} (2) \textbf{171} (2010), 557–570.
\par\smallskip\noindent\hangindent=3.8em\makebox[3.8em][l]{[MP]}D. Meiri and Y. Peres, \href{https://doi.org/10.1017/S014338579912100X}{Bi-invariant sets and measures have integer Hausdorff dimension}, \emph{Ergodic Theory Dynam. Systems} \textbf{19} (1999), 523–534.
\par\smallskip\noindent\hangindent=3.8em\makebox[3.8em][l]{[N]}\href{https://github.com/vibdev/torus-simplex}{Nondense orbits of $k$ multipliers on the $k$-torus}, companion note.
\par\smallskip\noindent\hangindent=3.8em\makebox[3.8em][l]{[S]}E. Sperner, Neuer Beweis für die Invarianz der Dimensionszahl und des Gebietes, \emph{Abh. Math. Sem. Univ. Hamburg} \textbf{6} (1928), 265–272.
\par\smallskip\noindent\hangindent=3.8em\makebox[3.8em][l]{[T]}\href{https://github.com/vibdev/torus-23}{The two-multiplier example}, companion note.
\par\smallskip\noindent\hangindent=3.8em\makebox[3.8em][l]{[Y]}H. Yu, \href{https://doi.org/10.1016/j.aim.2022.108289}{Times two, three, five orbits on $\mathbb T^2$}, \emph{Adv. Math.} \textbf{399} (2022), 108289.

\end{document}